\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.12in]{geometry}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[hidelinks,hyperfootnotes=false]{hyperref}
\hypersetup{
  pdftitle={Decidability of Unambiguous Parity Tree Automaton Recognizability},
  pdfauthor={Qian Peng and Peiwei Wu}
}
\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Dir}{\mathbb{D}}
\newcommand{\Trees}{\mathcal{T}}
\newcommand{\Thin}{\mathcal{C}}
\newcommand{\A}{\mathcal{A}}
\newcommand{\B}{\mathcal{B}}
\newcommand{\Prof}{\operatorname{Prof}}
\newcommand{\CB}{\operatorname{CB}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\Reach}{\operatorname{Reach}}
\newcommand{\Part}{\operatorname{Part}}
\newcommand{\WF}{\mathrm{WF}}
\newcommand{\lang}{\mathcal{L}}
\newcommand{\restr}[2]{#1\mathord{\upharpoonright}_{#2}}

\title{Decidability of Unambiguous\\Parity Tree Automaton Recognizability}
\author{Qian Peng\thanks{Corresponding author. Email: \texttt{qianpeng@student.unimelb.edu.au}} \and Peiwei Wu}
\date{January 1, 2027}

\begin{document}
\begingroup
\renewcommand{\thefootnote}{}
\maketitle
\endgroup

\begin{abstract}
We decide whether a given nondeterministic parity automaton on
infinite binary trees has an equivalent unambiguous parity tree
automaton. Whenever such an automaton exists, we construct one
without a prescribed bound on its size or priorities.

We prove a nonseparation theorem for bit-labelled trees.
Every unambiguous parity tree automaton that rejects the all-zero
tree also rejects a regular tree with at most countably many
all-zero branches. For an automaton with \(n\) states we construct
such a tree whose set of all-zero branches has
Cantor--Bendixson rank at most \(2^n-1\). A tree's profile records
the states from which it is accepted. The proof uses products of
transformations along closed walks to find a periodic branch on
which predicted and actual profiles agree.

The decision procedure searches for partitions of pairs of child
profiles into rectangles. A substitution lemma justifies simultaneous
changes to the countably many side subtrees along a branch. For a
nonempty language with an unambiguous presentation, the search includes
a candidate for which any incorrect prediction in an accepting run would
yield the forbidden separator. The periodic branch argument also rules out
monadic second-order choice of a leaf on thin ranked binary trees.
\end{abstract}

\section{Introduction and results}\label{sec:intro}

A nondeterministic tree automaton can check that some node carries a
mark by guessing a path to such a node. If several nodes are marked,
there may be several accepting runs. Can one recognize the same
language with at most one accepting run on each tree?

For a fixed automaton, a product construction tests unambiguity
by looking for two accepting runs that differ at some node of a
common input. The question above concerns the language. To answer
it negatively one has to rule out equivalent unambiguous automata
of every finite size and with arbitrarily many priorities.
Our main result settles this decision problem for regular tree
languages.

\begin{theorem}[Recognizability]\label{thm:decision}
There is an algorithm that, given a nondeterministic parity tree
automaton \(\A\) over a finite alphabet, decides whether some
unambiguous parity tree automaton \textup{(UPTA)} recognizes
\(\lang(\A)\). On a positive instance the algorithm constructs such
an automaton. It requires no input bound on its size or priorities.
\end{theorem}

The automata read full ordered infinite binary trees. We write
\(\Dir=\{0,1\}\) for the set of directions and
\(\Trees_\Sigma=\Sigma^{\Dir^*}\) for the space of trees over \(\Sigma\).

The example of a marked node plays a central role in the proof.
Over the alphabet \(\Dir\), a \emph{mark} is an occurrence of \(1\).
We denote by \(Z\) the tree without marks and by \(O\) the tree
marked everywhere. For \(t\in\Trees_{\Dir}\) we define
\[
\begin{aligned}
 B_0(t)&=\{\beta\in\Dir^\omega :
        t(\beta{\upharpoonright}i)=0\text{ for every }i\geq 0\},\\
 \Thin&=\{t\in\Trees_{\Dir}:B_0(t)\text{ is at most countable}\}.
\end{aligned}
\]
The prefix of length zero is the root. Thus a mark at the root
already excludes every branch from \(B_0(t)\). This set is closed
in Cantor space. We write \(\CB(F)\leq j\) if \(j\) successive
deletions of isolated points leave the closed set \(F\) empty.
The empty set has rank zero and a singleton has rank one.

To express what happens to acceptance when we erase all marks,
we consider runs from arbitrary states. For an automaton \(\B\),
the \emph{profile} \(\Prof_{\B}(t)\) is the set of states
from which \(t\) admits an accepting run. A state is unambiguous
if every input admits at most one accepting run from that state.
A trimmed automaton retains only states occurring in accepting
runs from its initial state.
A tree is regular if it is the unfolding of a finite rooted labelled
graph with two ordered successors at every vertex.

\begin{theorem}[Erasure and separation]\label{thm:erasure}
For a trimmed \(n\)-state UPTA \(\B\) over \(\Dir\) one can compute
a regular tree \(T\in\Thin\) satisfying
\begin{equation}\label{eq:erasure}
  \Prof_{\B}(T)\subseteq\Prof_{\B}(Z),
  \qquad \CB(B_0(T))\leq 2^n-1 .
\end{equation}
The same assertion holds whenever every state is unambiguous.
In particular, for every \(n\)-state UPTA rejecting \(Z\), there is
a regular tree in \(\Thin\) of the indicated rank bound that it
rejects. No finite-state UPTA language \(L\) satisfies
\(\Thin\subseteq L\subseteq\Trees_{\Dir}\setminus\{Z\}\).
\end{theorem}

The upper endpoint \(\Trees_{\Dir}\setminus\{Z\}\) is precisely the
open language of trees with at least one mark. In 2010, Carayol,
L\"oding, Niwi\'nski and Walukiewicz~\cite[\S4, Lemma~4.1 and Theorem~4.1]{CLNW}
proved that this language has no UPTA presentation.
In his ICALP 2018 paper,
Skrzypczak~\cite[p.~140:2, references~6 and~15]{Skrzypczak18}
also credits Niwi\'nski and Walukiewicz with this example and
identifies the one-sided decision problem of Theorem~\ref{thm:decision}.

The decision procedure needs a stronger statement. A separator is
free to reject any marked tree outside \(\Thin\), so the result for
the upper endpoint alone leaves open the possibility of a smaller
separator. Theorem~\ref{thm:erasure} excludes every such separator.
For an \(n\)-state UPTA rejecting \(Z\), it supplies a regular tree
in \(\Thin\) that the automaton rejects. The bound \(2^n-1\) applies
to the zero-branch set of this tree \emph{before} erasure.
Under statewise unambiguity, \eqref{eq:erasure} ensures that
erasing all marks on this single witness preserves acceptance
from every successful state at once. Section~\ref{sec:topology}
explains why Borel projection does not give nonseparation.

A related choice problem concerns ranked binary trees, in which
each node is either a leaf or has two ordered children. Such a tree
is \emph{thin} if it has at most countably many infinite branches.
Every thin tree has a leaf, since a tree without leaves would have
every binary branch. The difficulty is to single out one leaf by a
formula that works on all thin trees.

\begin{corollary}[Leaf choice]\label{cor:choice}
There is no monadic second-order formula \(\varphi(x)\) that selects
exactly one leaf on every thin ranked binary tree. This holds even
with no requirement on the formula outside the thin trees.
\end{corollary}

\paragraph{One-sided and two-sided recognizability.}
Bilkowski and Skrzypczak~\cite{BS} distinguished the one-sided
question from the problem of deciding whether both a language and
its complement admit unambiguous presentations. For the two-sided
problem, completeness of their procedure in the general case
depended on a conjecture about choice on thin
trees~\cite[Conjecture~1 and Theorem~5]{BS}.
Corollary~\ref{cor:choice} proves the leaf formulation
in~\cite[\S4]{BS} directly. Skrzypczak~\cite{Skrzypczak} studies
uniformization on thin trees. Applying Theorem~\ref{thm:decision}
separately to a language and its complement decides the two-sided
problem.

The search for an equivalent automaton subject to a restriction
also arises in the index problem. Niwi\'nski and
Walukiewicz~\cite{NWIndex} studied that problem for deterministic
input automata, and Colcombet and L\"oding~\cite{CL} reduced the
nondeterministic index problem to a boundedness problem. For
unambiguity we obtain a finite search from sections of the given
language.

\paragraph{Outline of the proof.}
How does the marked-node example enter the decision procedure?
The search constructs candidate automata that guess a set of
possible profiles at each node. On a nonempty positive instance we
can choose a candidate for which a wrong guess in a successful run
would yield an unambiguous separator.

Rejection of \(Z\) gives the player choosing directions a winning
strategy in the game on zero transitions. We work in a minimal
nonempty family of profiles closed under adjoining a zero root
and forming periodic zero spines. If a state losing on the
all-zero tree occurs in one of these profiles, then for each
decomposition of the profile into two child profiles, statewise
unambiguity forces a unique transition from that state. The
strategy selects a child, again in a losing state. The difficulty
is to realize the successive profiles on a single tree.
Sections~\ref{sec:monoid} and~\ref{sec:spine} use products along
closed walks to obtain such a realization on a periodic branch.
The strategy would then trace a rejecting branch in a successful
run.
Sections~\ref{sec:erasure} and~\ref{sec:compute} turn this argument
into the erasure theorem with its rank bound.
Section~\ref{sec:choice} applies the same argument to the path
leading to a selected leaf.

For the reduction, a rectangle specifies the two sets of profiles
allowed at the children of a node. Partitioning the possible pairs
into rectangles makes the choice unique once the true child profiles
are known. On an infinite tree, however, locally consistent guesses
can be wrong. To constrain them along a branch, we must account for
all the subtrees hanging off that branch at once.
Section~\ref{sec:substitution} proves a simultaneous substitution
property for these subtrees. In Section~\ref{sec:search} we use
it to construct the candidate on nonempty positive instances. If a guess
in a successful run were wrong, marking the positions at which
we replace subtrees would give the forbidden separator.

Section~\ref{sec:square} illustrates the role of closed walks in
the finite argument, and Section~\ref{sec:checks} describes the
finite checks of the constructions.

\section{Automata and effective operations}\label{sec:prelim}

A parity tree automaton has a finite state set \(Q\), an initial
state \(q_{\mathrm{in}}\), a transition relation
\(\Delta\subseteq Q\times\Sigma\times Q\times Q\) and a priority
map \(\Omega:Q\to\mathbb{N}\). We call the transitions \emph{rows}.
We write \(t_v(u)=t(vu)\) for the cone rooted at \(v\).
A run from \(q\) is a labelling \(\rho:\Dir^*\to Q\) with
\(\rho(\epsilon)=q\) such that
\[
 (\rho(v),t(v),\rho(v0),\rho(v1))\in\Delta
 \quad\text{for every }v\in\Dir^*.
\]
The run is successful if on every branch the largest priority
occurring infinitely often is even. A UPTA admits at most one
successful state labelling from \(q_{\mathrm{in}}\) on each input.
Since the transition relation is a set, a repeated row gives no
additional choice.

Since acceptance on a branch depends only on its tail and a
branch meets an antichain at most once, we can replace entire
subtrees simultaneously.

\begin{lemma}[Grafting]\label{lem:grafting}
In any parity tree automaton, replacing cones at an antichain of
nodes by trees with the same respective profiles preserves the
profile at the root. For a UPTA with nonempty language, trimming
preserves the language and makes every retained state unambiguous
on all inputs.
\end{lemma}
\begin{proof}
Given a successful run on the original tree, we retain it outside
the cones. At each hole the entering state belongs to the profile
of the replacement, so there is a successful run to graft at that
hole. Each branch either misses the antichain or has a tail in one
of the grafted runs. The same argument in the reverse direction
gives equality of profiles, even for an infinite antichain.

For each retained state \(q\) there is an accepting run from the
initial state in which it occurs. At this occurrence we can insert
any tree together with a successful run from \(q\) on that tree.
All states of the inserted run are therefore retained. Two distinct
successful runs on the same inserted tree would yield two distinct
accepting runs from the initial state on the same input.
\end{proof}

For a letter \(a\) and child profiles \(x,y\), the parent profile is
\begin{equation}\label{eq:parent}
 f_a(x,y)=\{q:\text{some }(q,a,l,r)\in\Delta
                         \text{ has } l\in x,\ r\in y\}.
\end{equation}
Indeed, a row witnessing membership extends to an accepting run by
grafting successful runs on the two children. Conversely, the root
row of any accepting run witnesses membership. If every state is
unambiguous and \(x,y\) are realizable, then for each
\(q\in f_a(x,y)\) this row is unique. Two distinct rows would
extend on the same pair of realizing trees to distinct accepting
runs from \(q\).

\paragraph{Effective tests on trees and words.}
We use the effective correspondence between monadic second-order
logic (MSO) on the binary tree and regular tree languages, together
with decidability of emptiness~\cite{Rabin}. In MSO a run is a
partition of the nodes into state predicates. A priority occurs
infinitely often on a quantified branch if beyond each node some
later node has that priority. This expresses acceptance and its
negation, also for a run starting at a designated node. In
particular we can test exact profiles, language inclusion,
occurrence of a state in an accepting run from the initial state
and existence of two distinct such runs on a common input.

We shall also need regular witnesses. In the nonemptiness game,
one player chooses a letter and a row and the other chooses a
child. A player unable to move loses. A winning strategy for the
first player unfolds to a successful run on some tree. Conversely,
a successful run gives a winning strategy that remembers the input
address. By positional determinacy of parity games~\cite{Zielonka},
a nonempty language therefore contains a regular tree. For membership
on a fixed regular tree the game also records the current generator
vertex, which determines the letter. Both games are finite and can
be solved, for instance, by enumerating positional strategies and
checking the reachable cycles, with losing sinks for missing moves.

For regular languages of infinite words we use effective Boolean
operations, letter projection and determinization~\cite{Piterman}.
A nondeterministic parity word automaton can be simulated by a
B\"uchi automaton that guesses an even recurrent maximum and a
position beyond which no larger priority occurs, and checks that
the guessed priority recurs infinitely often. After determinization
and completion if necessary, adding one to every priority complements
the language, since it reverses parity and preserves order. Union
and projection use nondeterministic choice, and intersection follows
by complementation and union. In particular, a Boolean combination
of path conditions admits a deterministic parity word monitor.

\section{Fixed points and products along closed walks}\label{sec:monoid}

Along a branch, fixing the subtree on one side leaves a unary
operation on the profile of the continuing child. A finite segment
of the branch thus acts by a product of transformations, read from
the bottom up. If this product is constant, the profile at the top
is independent of the profile at the bottom. Our aim in this section
is to find such a segment in a strongly connected graph of possible
continuations.

We work with a transformation monoid \(M\) on a finite nonempty
set \(X\). Products act in function order, so \(gh(x)=g(h(x))\),
and \(\rank(g)=|g(X)|\). Our standing hypothesis is that
\begin{equation}\label{eq:fix}
  \text{for every }m\in M\text{ there is some }x\in X
                          \text{ with }m(x)=x .
\end{equation}
The fixed point may depend on \(m\). For \(a,z\in X\), the
directed graph \(D(a,z)\) on \(X\) has edges
\[
                 m(a)\longrightarrow m(z) \qquad (m\in M).
\]
Left multiplication shows that every member of \(M\) takes edges
to edges. We allow loops and walks with repeated vertices or
edges. We write \(\Reach(x)\) for the set of vertices reachable
from \(x\) in the graph under discussion, including \(x\) itself.

The identity gives an edge from the first point of the pair to
the second. The next lemma says that, with the first point
prescribed, we can choose the second so as to preclude any return.

\begin{lemma}[Directed comparison]\label{lem:compare}
If \(|X|\geq 2\), for each \(a\in X\) there exists \(z\ne a\)
such that \(a\) is unreachable from \(z\) in \(D(a,z)\).
\end{lemma}
\begin{proof}
We argue by induction on \(|X|\). An equivalence relation is
invariant if equivalent points have equivalent images under
every \(m\in M\). If there is an invariant equivalence other
than equality and the universal relation, the action on its
classes still satisfies~\eqref{eq:fix}. By induction, the class
of \(a\) admits a second class with the required property. Any
representative \(z\) of that class works, since a return walk
from \(z\) to \(a\) would project to a return walk on the classes.

We may therefore assume that the only invariant equivalences are
the two trivial ones. If the conclusion fails at \(a\), then for
each \(z\ne a\) the edge \(a\to z\) lies on a closed walk.
The equivalence of belonging to the same strongly connected
component of \(D(a,z)\) is invariant, since maps preserve walks.
It identifies \(a\) and \(z\), so it is universal.
Thus \(D(a,z)\) is strongly connected for every \(z\ne a\).

We now construct a transitive permutation group on a smallest
nonsingleton image. We denote by \(r\) the least rank greater
than one attained in \(M\). It exists since \(\id\in M\).
We first show that some map \(k\) of rank \(r\) satisfies
\(a\in k(X)\). For any map \(h\) of rank \(r\) and distinct
\(u,v\in h(X)\), the undirected graph with edges
\(\{m(u),m(v)\}\) for \(m\in M\) is connected. Indeed, its
connectivity relation is invariant and identifies \(u,v\).
Consequently a nonloop edge is incident with \(a\). For the
corresponding map \(m\), the rank of \(k=mh\) lies between two
and \(r\), hence equals \(r\), and its image contains \(a\).

We put \(J=k(X)\) and choose \(z\in J\setminus\{a\}\). The image
under \(k\) of \(D(a,z)\) is a strongly connected graph on \(J\).
For any nonloop edge \(km(a)\to km(z)\) in this graph,
\(km(J)\) contains at least two points. It is the image of \(kmk\)
and is contained in \(J\). Minimality of \(r\) forces \(km(J)=J\),
so \(km\) acts on \(J\) by a permutation.

The restrictions to \(J\) of all \(h'\) in \(M\) with
\(h'(X)\subseteq J\) and \(h'(J)=J\) form a permutation group
\(G\). The nonloop edges supply such maps, composition preserves
both conditions, and positive powers yield the identity and
inverses. Every such permutation fixes a point of \(J\), since
a fixed point of \(h'\) belongs to its image. On the other hand,
every vertex of \(J\) starts a nonloop edge, so each is the image
of \(a\) under a member of \(G\). The action is transitive.

This contradicts Jordan's derangement theorem~\cite{Jordan}.
Indeed, the number of pairs \((g,x)\in G\times J\) with \(g(x)=x\)
can be counted in two ways. Each stabilizer has size \(|G|/|J|\),
giving \(|G|\) pairs. Counting by permutations gives more than
\(|G|\) because every element fixes a point and the identity
fixes at least two.
\end{proof}

We will use this comparison for pairs that can be mapped back to
their starting values. A pair \((p,y)\) is \emph{reversible from
\((a,z)\)} if there exist \(t,b\in M\) such that
\begin{equation}\label{eq:reverse}
 (t(a),t(z))=(p,y),\qquad (b(p),b(y))=(a,z).
\end{equation}
If \(z\) has no walk back to \(a\) in \(D(a,z)\), then for every
such pair
\begin{equation}\label{eq:decrease}
              \Reach(y)\subsetneq\Reach(p).
\end{equation}
Indeed, \(p\to y\) is an edge, and applying \(b\) to a return walk
would give a walk from \(z\) to \(a\). In particular the first
coordinates of reversible pairs cannot cover \(X\). A point with
a reachable set of minimum size cannot be a first coordinate.

We now return to products along walks. The label on each edge
maps the value at its head back to the value at its tail. Thus a
closed walk fixes the value at its base vertex. If no product
were constant, a return of minimum rank at that vertex would
supply reversible pairs with every possible first coordinate.

\begin{lemma}[Constant product]\label{lem:constant}
Let \(K\) be a finite strongly connected directed graph with at
least one edge. Suppose that \(\pi:V(K)\to X\) is onto and that
each edge \(v\to w\) carries a map \(h\in M\) with
\(h(\pi(w))=\pi(v)\). Give a walk the product of its labels in
traversal order, first label outermost. Then some nonempty walk
has a constant product on \(X\).
\end{lemma}
\begin{proof}
We argue by contradiction, assuming that all nonempty walk
products have rank at least two. For a fixed vertex \(o\) we put
\(a=\pi(o)\) and minimize rank over nonempty \emph{closed walks
at \(o\)}. Some positive power of a minimizing product is
idempotent. Indeed, the powers of the product are eventually
periodic, so any exponent beyond the preperiod and divisible by
the period suffices. This power is again the product of a nonempty closed
walk at \(o\), and taking powers cannot increase rank. Writing
\(e\) for the resulting idempotent and \(I=e(X)\) for its image,
we have \(e(a)=a\). Moreover, \(e\) fixes \(I\) pointwise and
\(|I|\geq 2\).

The maps \(eme\) for \(m\in M\), restricted to \(I\), form a monoid
on \(I\) with identity \(\restr{e}{I}\). Each fixes a point in \(I\)
by~\eqref{eq:fix}, since its entire image lies there.
Lemma~\ref{lem:compare} gives \(z\in I\setminus\{a\}\) with no
return to \(a\) for this monoid. The same holds in \(D(a,z)\)
on \(X\). Applying \(e\) to a putative return walk would preserve
its endpoints and replace each edge by one of the form
\(eme(a)\to eme(z)\).

For an arbitrary \(p\in X\), surjectivity gives a vertex \(v\)
with \(\pi(v)=p\). By strong connectivity there are walks with
products \(s\) from \(o\) to \(v\) and \(t\) from \(v\) to \(o\).
Empty walks have identity product. Thus \(s(p)=a\) and \(t(a)=p\).
The product
\[
                            g=e s t e
\]
comes from a nonempty closed walk at \(o\). Its image lies in
\(I\), and by minimality its rank is at least \(|I|\).
Moreover \(g(I)=g(X)\) since \(ge=g\). Hence \(g\) permutes \(I\).
For some \(j\geq 1\), the power \(g^j\) is the identity there.
This gives a left inverse on the whole image, since
\begin{equation}\label{eq:inverse}
 b=g^{j-1}e s\in M,\qquad
 b t(x)=g^{j-1}e s t(x)=g^j(x)=x\quad (x\in I).
\end{equation}
In particular \((p,t(z))\) is reversible from \((a,z)\).
This holds for every \(p\), contradicting~\eqref{eq:decrease}.
\end{proof}

\begin{remark}\label{rem:coverage}
The minimum in the proof ranges only over returns to a fixed
vertex. The resulting \(e,a\) would have the following necessary
property if all nonempty walks had nonconstant products. For
\emph{each} \(z\in e(X)\setminus\{a\}\), the first coordinates of
pairs reversible from \((a,z)\) would cover \(X\). We call this
the \emph{coverage condition}. The same left inverse in
\eqref{eq:inverse} actually works for all points of \(I\) at once.
\end{remark}

\section{Decompositions along periodic spines}\label{sec:spine}

A periodic branch has two descriptions. We can build the infinite
tree and evaluate it, or we can assign values along the branch
that satisfy the local equations. The two descriptions need not
agree, since the product around a period may have several fixed
points. We show that a graph offering a continuation for every
decomposition admits a walk on which they do agree. The formulation
applies both to profiles and to the choice of a leaf.

We work with a finite nonempty set \(S\) and a binary operation
\(f\). A \emph{spine letter} \((d,s)\in\Dir\times S\) specifies
the direction \(d\) of the continuing child and the value \(s\)
of the opposite child. For a value \(x\) at the continuing child,
the parent value is given by
\[
      u_{0,s}(x)=f(x,s),\qquad u_{1,s}(x)=f(s,x).
\]
For a nonempty word \(w=c_0\cdots c_{m-1}\) of spine letters, we
write \(h(w)=u_{c_0}\cdots u_{c_{m-1}}\), where \(u_{(d,s)}=u_{d,s}\),
and \(\operatorname{rot}(w)=c_1\cdots c_{m-1}c_0\).
We assume that an operation \(\lambda\) assigns to each such word
a value in \(S\) satisfying
\begin{equation}\label{eq:rotate}
 \lambda(w)=u_{c_0}\bigl(\lambda(\operatorname{rot}(w))\bigr).
\end{equation}
In our applications \(\lambda(w)\) is the value of the infinite
spine \(w^\omega\) with the prescribed side values. Iterating
the rotation equation gives \(h(w)(\lambda(w))=\lambda(w)\).
We retain the value selected by the infinite tree even when
\(h(w)\) has other fixed points.

A subset is \emph{closed} if it is closed under \(f\) and contains
\(\lambda(w)\) for every word with side values in the subset.
We fix an inclusion-minimal nonempty closed subset \(P\) of \(S\).
Every value in it admits a binary decomposition, that is,
\begin{equation}\label{eq:onto}
                              f(P,P)=P .
\end{equation}
Indeed, \(f(P,P)\) is nonempty and closed under \(f\). It contains
the value of every periodic spine over \(P\) by~\eqref{eq:rotate},
since the rotated value also belongs to \(P\). Minimality yields
\eqref{eq:onto}. The monoid \(M\) on \(P\) generated by the
\(u_{d,s}\) with \(s\in P\) satisfies~\eqref{eq:fix}, since every
nonempty product fixes its spine value.

We now consider a finite directed graph whose vertices \(v\)
carry values \(\pi(v)\in P\). For every vertex \(v\) and every
decomposition \(\pi(v)=f(x_0,x_1)\) over \(P\), the graph must
contain at least one edge
\begin{equation}\label{eq:edge}
 v\xrightarrow{\ (d,x_{1-d})\ }v'
       \quad\text{with}\quad \pi(v')=x_d,\qquad d\in\Dir .
\end{equation}
Only edges of this form are allowed. We distinguish letters even
when they induce the same map. A walk \(v_0,v_1,\ldots\)
\emph{realizes} a periodic spine \(w^\omega\) if its edge letters
spell \(w^\omega\) and
\begin{equation}\label{eq:realize}
         \pi(v_i)=\lambda(\operatorname{rot}^i(w))
                   \quad\text{for all }i\geq 0.
\end{equation}

\begin{proposition}[Realization of a periodic spine]\label{prop:spine}
Every nonempty graph satisfying~\eqref{eq:edge} for all
decompositions over \(P\) has an infinite walk realizing a periodic
spine.
\end{proposition}
\begin{proof}
If there is no such walk, we derive two incompatible properties
of a bottom strongly connected component. Every vertex has an
outgoing edge by~\eqref{eq:onto}, so any such component \(K\)
contains an edge and has no edge leading out of it.

First, every value occurs in \(K\). To see this, we show that
the set \(C=P\setminus\pi(V(K))\) of omitted values is closed.
If \(x_0,x_1\in C\), then \(f(x_0,x_1)\in C\), since an occurrence
in \(K\) would require an edge in \(K\) to one of the omitted
values. For a word \(w\) with sides in \(C\), we write
\(p_i=\lambda(\operatorname{rot}^i(w))\in P\). If \(p_0\) occurred
in \(K\), we could apply~\eqref{eq:edge} successively to the
decompositions of \(p_i\) given by~\eqref{eq:rotate}. At each step
the side value is omitted, so an edge in \(K\) must follow the
prescribed direction and arrive at \(p_{i+1}\). This would realize
\(w^\omega\). Hence \(\lambda(w)\in C\). Since \(C\) is closed and
proper, minimality implies that it is empty.

Second, no nonempty walk in \(K\) has constant product. Indeed,
we could close such a walk by appending a return walk. The product
would remain constant because the appended factors act first.
If \(w\) is the word of the closed walk and \(p_0,\ldots,p_m=p_0\)
are its vertex values, each edge map takes the next value to the
preceding one. Thus \(h(w)\) is constant with value \(p_0\), and
its fixed point \(\lambda(w)\) must equal \(p_0\). Working
backwards from position \(m\) using~\eqref{eq:rotate} now gives
\(p_i=\lambda(\operatorname{rot}^i(w))\) at every position.
Repeating the walk realizes \(w^\omega\), again a contradiction.

By the first assertion \(\pi\) is onto on \(K\). Since each edge
has the compatibility required in Lemma~\ref{lem:constant}, that
lemma contradicts the second assertion.
\end{proof}

\section{Erasing marks in an unambiguous automaton}\label{sec:erasure}

Our aim is to build a regular tree on which erasing every mark
preserves acceptance from all successful states at once. We start
with the fully marked tree. Adding a zero root above two trees
and forming a periodic zero spine both preserve countability of
the set of all-zero branches. These two operations give precisely
the closure properties used in the preceding section.

Throughout this section \(\B\) is a bit-labelled UPTA in which
every state is unambiguous. We abbreviate \(\Prof_{\B}\) to
\(\Prof\) and \(f_0\) of~\eqref{eq:parent} to \(f\).
A word \(w\) with realizable side profiles describes a tree with
a zero-labelled spine along which the directions and side profiles
repeat periodically. We denote its root profile by \(\lambda(w)\).
The side cones form an antichain, so Lemma~\ref{lem:grafting}
makes the profile independent of the particular realizations.
Removing the first spine node gives~\eqref{eq:rotate}.

The construction starts with \(S_0=\{\Prof(O)\}\) and proceeds
in rounds. For \(j\geq 0\) we put
\begin{equation}\label{eq:round}
 S_{j+1}=S_j\ \cup\ f(S_j,S_j)\
              \cup\ \{\lambda(w):w\in(\Dir\times S_j)^+\}.
\end{equation}
Here \(+\) denotes nonempty finite words. The sequence is increasing
and stabilizes, since there are only finitely many profiles.
We denote its final value by \(S\). Each profile introduced has a
regular representative in \(\Thin\). For a binary combination a
new zero root joins two earlier representatives. For a periodic
spine a finite cycle carries the earlier representatives on its
sides. An all-zero branch either stays on the spine or enters one
of countably many side cones, which proves the assertion by
induction. We fix a minimal nonempty closed \(P\subseteq S\)
as in Section~\ref{sec:spine}.

The game on zero transitions comes from Carayol, L\"oding,
Niwi\'nski and Walukiewicz~\cite[\S4, Lemma~4.1]{CLNW}.
For an automaton rejecting \(Z\), their positional strategy
traces a path to a mark in each accepting run. A UPTA for the
upper endpoint would therefore give an MSO choice function on
all nonempty sets of nodes, yielding the contradiction
in~\cite[Theorem~4.1]{CLNW}.
Skrzypczak~\cite[p.~140:2]{Skrzypczak18} recalls this example.

We apply the strategy at any state losing on \(Z\). If such a
state belonged to a profile in \(P\), then for every decomposition
within this family the strategy would select a child whose
profile again contains a losing state. Proposition~\ref{prop:spine}
would force the strategy to follow a periodic zero spine forever
in a successful run.

\begin{lemma}\label{lem:inclusion}
Every \(p\in P\) satisfies \(p\subseteq\Prof(Z)\).
\end{lemma}
\begin{proof}
A state \(q\) is \emph{essential} if \(q\notin\Prof(Z)\).
In the membership game for \(Z\), Automaton at \(q\) offers a
row \((q,0,l,r)\) and Pathfinder chooses one of its two children.
The priorities are those of the successive states. Automaton loses
if no row is available. Positional determinacy gives Pathfinder a
single positional strategy \(\sigma\) winning from all essential
states. After any row offered at an essential state, the chosen
child state is again essential, since otherwise Automaton could
win from that child. Every infinite play from such a state
following \(\sigma\) has odd recurrent maximum.

The vertices of our graph are the pairs \((p,q)\) with \(p\in P\)
and \(q\in p\) essential, and \(\pi(p,q)=p\).
For each decomposition \(p=f(x_0,x_1)\) over \(P\) there is a
unique row \((q,0,q_0,q_1)\) with \(q_i\in x_i\), by
\eqref{eq:parent} and statewise unambiguity. If \(\sigma\)
chooses \(d\) on this row, the corresponding edge is
\[
 (p,q)\xrightarrow{\ (d,x_{1-d})\ }(x_d,q_d).
\]
Essentiality of the chosen child makes the endpoint a vertex,
so the graph satisfies~\eqref{eq:edge}.

If the graph is nonempty, Proposition~\ref{prop:spine} gives a
walk realizing some \(w^\omega\). In the tree obtained by
realizing the side profiles, the profile at each spine position
is the corresponding vertex profile by~\eqref{eq:realize}.
In particular there is a successful run from the starting state.
At the first node the two actual child profiles force this run
to use the row that defined the first edge. The child selected
by the strategy therefore carries the state of the next vertex.
By induction, the states of the run along the spine form a play
on zero letters consistent with \(\sigma\). Its recurrent maximum
is odd, contradicting acceptance on this branch. Thus the graph
is empty.
\end{proof}

The profile inclusion in Theorem~\ref{thm:erasure} now holds
for any representative of a member of \(P\), even when \(P\) consists
only of the empty profile. To compute a witness it suffices to
recognize the inclusion as soon as it holds. We need never
identify \(P\) itself.

\section{Computing witnesses and bounding their rank}\label{sec:compute}

Each round ranges over periods of arbitrary length. We first show
how to replace this infinite family by finitely many relations.
The number of rounds will then bound the rank of the witness.

\subsection{Finite summaries of periods}

One-vertex membership games give the profiles of \(O\) and \(Z\).
To evaluate a periodic spine we need to know which states can
occur at consecutive period boundaries and the largest priority
seen during each traversal. In a round of~\eqref{eq:round}, each letter
\((d,s)\) with \(s\in S_j\) gives the relation
\[
 R_{d,s}=\{(q,\Omega(q),q_d):
                 (q,0,q_0,q_1)\in\Delta,\ q_{1-d}\in s\}.
\]
For relations \(R,U\subseteq Q\times\Omega(Q)\times Q\) we set
\[
 R\cdot U=\{(q,\max(i,k),r):
     \text{some }p\text{ satisfies }(q,i,p)\in R,\ (p,k,r)\in U\}.
\]
The product \(R_w\) describes precisely the traversals of the
segment with successful side runs. Each triple records the two
boundary states and the maximum priority attained from the
entering state up to, but excluding, the next boundary state.
Joining traversals at a common state proves this interpretation
and associativity of the product.

\begin{lemma}\label{lem:period}
Regard every \((q,i,r)\in R_w\) as an edge \(q\to r\) labelled
\(i\). Then \(\lambda(w)\) consists of precisely the states from
which some nonempty closed walk of even maximum label is reachable.
\end{lemma}
\begin{proof}
A successful run induces a walk by restriction to the period
boundaries along the spine. Since all blocks have the same
finite length and their labels are their maxima, the recurrent
maximum of the walk is even. On a tail where no larger label
occurs, some edge carrying this maximum appears infinitely often.
The segment from one occurrence up to, but excluding, the next
is the required closed walk.

Conversely, a path to such a closed walk followed by infinitely
many repetitions of it has even recurrent maximum. Each edge
admits a realizing segment with successful side runs. Joining
these segments gives a successful run, since every branch other
than the spine eventually enters a side cone.
\end{proof}

Starting with the letter relations, we close under appending a
single letter and retain one word for each distinct product.
There are at most \(2^{|Q|^2|\Omega(Q)|}\) relations. Equal products
remain equal after extension and have the same periodic profile
by Lemma~\ref{lem:period}. For the reachability test, an edge
\(q\xrightarrow{i}r\) of even label can serve as the maximum
on a closed walk exactly when \(r\) reaches \(q\) using only
labels at most \(i\). The desired profile consists of all states
that can reach the source of some such edge without any restriction
on the labels along the way.

Thus each round of~\eqref{eq:round} is effective. For each new
profile the algorithm stores a generator obtained from its first
binary construction or from a stored period with side generators
from the preceding round. It stops as soon as a recorded profile
is included in \(\Prof(Z)\). By Lemma~\ref{lem:inclusion} this
happens no later than stabilization.

\subsection{The rank of the witness}

The two operations in a round differ in their effect on the
zero-branch set. A binary combination separates the two sets
into disjoint cylinders. On a periodic spine, branches leaving
at later and later positions can also accumulate at the spine
itself.

We write \(F^{(0)}=F\) and denote by \(F^{(j+1)}\) the set of
nonisolated points of \(F^{(j)}\). For a clopen cylinder
\(U\subseteq\Dir^\omega\) we have
\((F\cap U)^{(j)}=F^{(j)}\cap U\) by induction, since isolation
can be tested within \(U\). Prefixing is a homeomorphism onto a
cylinder.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:erasure}]
The representative at round zero is \(O\), whose zero-branch
set is empty. If the representatives at round \(j\) have rank
at most \(j\), a binary combination preserves that bound by the
calculation for the two child cylinders. For a periodic spine,
after \(j\) derivatives no point remains in any side cylinder.
At most the spine itself remains, and one further derivative
removes it.
Thus a profile first introduced at round \(j\) has a recorded
representative of rank at most \(j\).

There are at most \(2^n\) profiles. We start with one and gain at
least one in every strict round, so the algorithm finds a witness
by round \(2^n-1\). For a general UPTA rejecting \(Z\) with
nonempty language, Lemma~\ref{lem:grafting} allows us to trim
the automaton and apply the result to the retained states.
The initial state rejects the witness, and trimming cannot
increase the bound. If the language is empty, \(O\) itself
suffices for rejection.
\end{proof}

\subsection{Dependence on the number of states}\label{sec:rights}

Can a fixed finite rank suffice for all automata? For \(k\geq 0\)
we denote by \(L_k\) the language of trees having a mark at an
address with at most \(k\) right steps. Rejection forces a whole
closed set of branches to be free of marks. Its rank grows with
the number of right steps allowed.

\begin{proposition}\label{prop:budget}
A UPTA with \(2k+2\) states recognizes \(L_k\). It rejects \(Z\),
and every tree \(t\) it rejects satisfies
\(B_0(t)^{(k)}\ne\varnothing\). There is a regular rejected tree
with zero-branch rank exactly \(k+1\).
\end{proposition}
\begin{proof}
At a zero node the search gives precedence to the right subtree
if a mark is reachable within budget by taking a right step there.
A search continuing to the left must certify that no such mark
exists.

The search states \(s_0,\ldots,s_k\) have priority one. The absence
states \(b_0,\ldots,b_{k-1}\) and the universal state \(u\) have
priority zero. The initial state is \(s_k\), and we write
\(b_{-1}=u\). State \(u\) sends \(u\) to both children on both
letters. An absence state \(b_j\) has just one row, on zero, sending
\((b_j,b_{j-1})\). It checks deterministically that no mark can
be reached with at most \(j\) right steps. On a mark every \(s_j\)
sends \((u,u)\). On zero its choices are
\[
         (s_j,b_{j-1})\qquad\text{and, if }j>0,\qquad (u,s_{j-1}).
\]
An infinite search fails by priority one, so a successful search
reaches a mark within budget. Conversely, when \(j=0\) the search
can only follow the leftmost branch. For \(j>0\) it follows that
branch up to the first mark or the first zero node whose right
subtree contains a mark within budget \(j-1\), whichever comes
first. If a mark is reachable within budget \(j\), its address
either stays on the leftmost branch or has a first right step,
so one of these events occurs. At earlier nodes the absence
checks succeed. At the event the automaton either accepts
immediately or continues by induction in the right subtree.
The absence check makes the two choices disjoint, giving a
unique successful run whenever one exists.

The set \(F_k\) of binary sequences with at most \(k\) right steps
is closed. Its isolated points are precisely the sequences with
\(k\) such steps. Thus \(F_0\) is a singleton and for \(k>0\)
the first derivative of \(F_k\) is \(F_{k-1}\). Rejection implies
\(F_k\subseteq B_0(t)\), so monotonicity of derivatives proves
the lower bound. Marking precisely the addresses with more than
\(k\) right steps gives a regular rejected tree with
\(B_0(t)=F_k\).
\end{proof}

In particular, for each fixed finite \(k\), a UPTA can accept all
trees of zero-branch rank at most \(k\) while rejecting \(Z\).
The example leaves open the optimal dependence of the witness
rank on the number of states.

\section{Borel separation and the accepting-run relation}\label{sec:topology}

Unambiguity is a restriction on the sections of the accepting-run
relation. It is natural to ask whether the separation theorem
follows from a projection theorem for such relations. We give the
tree and run spaces their product topologies over finite discrete
alphabets. The open language
\[
    \bigcup_{v\in\Dir^*}\{t:t(v)=1\}
                  =\Trees_{\Dir}\setminus\{Z\}
\]
separates \(\Thin\) from \(\{Z\}\). The obstruction in
Theorem~\ref{thm:erasure} is therefore specific to unambiguous
automata. Two examples explain why neither countability of the
sections nor boundedness of ranks yields this obstruction.

\paragraph{Borel projection and uniqueness of runs.}
The Lusin--Novikov theorem gives Borel projection for a Borel
relation with countable sections on standard Borel spaces
\cite[Section~18]{Kechris}. Unambiguity bounds the size of each
section, but acceptance still quantifies over all branches.
Even a deterministic automaton can have a non-Borel accepting-run
relation.

For example, \(L_{\mathrm{fin}}\) consists of trees on which
every branch sees only finitely many marks. A deterministic
automaton for this language has states \(0,1\) with their own
numbers as priorities. It starts in \(0\) and sends the current
input bit to both children. The one-step delay preserves recurrent
priorities, and the unique run \(r(t)\) varies continuously with \(t\).

We reduce well-foundedness to this language. The prefix-closed
trees \(S\subseteq\mathbb{N}^{<\omega}\) on the naturals carry
the subspace topology on their characteristic functions. The set
\(\WF\) of those with no infinite branch is
non-Borel~\cite[Section~27]{Kechris}. Our coding puts
\(t_S(v)=1\) exactly when
\[
   v=0^{i_1}1\,0^{i_2}1\cdots 0^{i_m}1,\qquad
             m\geq 1,\quad (i_1,\ldots,i_m)\in S .
\]
Each output coordinate depends on at most one membership bit of
\(S\). A branch of \(S\) gives infinitely many marks along its
encoding. Conversely, infinitely many marked prefixes on one
binary branch yield an infinite sequence all of whose finite
prefixes belong to \(S\), by prefix closure. Hence
\(t_S\in L_{\mathrm{fin}}\) exactly when \(S\in\WF\).
This is a continuous reduction, so \(L_{\mathrm{fin}}\) is
non-Borel. Its accepting-run relation must be non-Borel as well,
since its preimage under \(t\mapsto(t,r(t))\) is
\(L_{\mathrm{fin}}\). The topological analysis
in~\cite{NWGap} treats deterministic tree languages more generally.

\paragraph{Boundedness and the direction of inclusion.}
A second coding reduces \(\WF\) to \(\Thin\) itself. This time
each index in a binary address occupies a block \(0^i1b\), with
\(b\) an arbitrary bit. We read blocks from the left, ignoring
an incomplete final block. An address receives label zero if each
nonempty prefix of the sequence of completed indices belongs to
\(S\), and one otherwise. This coding is continuous. If \(S\)
has an infinite branch, the independent choices of the bits \(b\)
along it give uncountably many all-zero branches. If \(S\) is
well founded, an all-zero branch can complete only finitely many
blocks, so its directions are eventually all zeros. There are
only countably many such branches.

Thus \(\Thin\) is non-Borel and admits no Borel separator from
its \emph{whole complement}. For separation from the singleton
\(\{Z\}\), however, the separator may contain trees outside
\(\Thin\). Analytic boundedness for a coanalytic rank controls
analytic \emph{subsets} of the rank's domain~\cite[Section~35]{Kechris}.
It gives no such bound for a language required to contain that
domain. The proof of Lemma~\ref{lem:inclusion} instead uses the
uniqueness of the row for a given state and pair of realizable
child profiles.

\section{Choosing a leaf on a thin tree}\label{sec:choice}

For Corollary~\ref{cor:choice}, the object that must be unique
is the selected leaf. An automaton recognizing the formula may
have many accepting runs on the same flagged tree. We show that
uniqueness of the leaf alone determines which child must contain
it. A periodic spine will then force the leaf to lie at arbitrarily
large depth.

\begin{proof}[Proof of Corollary~\ref{cor:choice}]
We argue by contradiction. If \(\varphi(x)\) selects exactly one
leaf of every thin ranked binary tree, we can recognize the
selection by flagging a leaf. We encode a ranked tree by a full
infinite tree with symbols for binary nodes, leaves and padding
below leaves. The active nodes and correctness of the padding
are MSO-definable. Relativizing the quantifiers of \(\varphi\)
to the active tree and using the flag for the free variable
gives, by the MSO correspondence, a parity automaton \(\A\)
recognizing precisely the correct encodings with one flag,
placed on a leaf satisfying \(\varphi\).

With each unflagged ranked tree \(t\) we associate a record
\(p(t)=(H_0(t),H_1(t))\) consisting of two sets of states.
The first is the profile on the unflagged input, while
\(q\in H_1(t)\) means that flagging some single leaf of \(t\)
permits acceptance from \(q\). Both sets refer to the same
automaton \(\A\). If \(F\) is the profile operation for an
unflagged binary node, the parent record for \(x=(x^0,x^1)\)
and \(y=(y^0,y^1)\) is
\begin{equation}\label{eq:record}
 f(x,y)=\bigl(F(x^0,y^0),\ F(x^1,y^0)\cup F(x^0,y^1)\bigr).
\end{equation}
The two terms of the union distinguish which child contains the
flagged leaf.

The record of an infinite binary spine depends only on its
directions and side records. For \(H_0\) this follows from
grafting. For \(H_1\) a witnessing leaf lies in a particular
side cone. Its replacement admits a witnessing leaf for the
same entering state, while all other cones can be replaced
using \(H_0\). The argument works in both directions. Thus
periodic spines have well-defined records satisfying~\eqref{eq:rotate}.
Within the closure of the single-leaf record under~\eqref{eq:record}
and periodic spines we choose a minimal nonempty closed set \(P\).
Every record in it has a thin realization, since a spine adds
at most one infinite branch to the countable union from its sides.

For \(p\in P\) the graph has a vertex \((p,q)\) precisely when on
\emph{every} thin realization of \(p\) there is exactly one leaf
whose flagging permits acceptance from \(q\). In particular,
\((p,q_{\mathrm{in}})\) is present for each \(p\in P\).
Given a vertex and a decomposition \(p=f(x_0,x_1)\) over \(P\),
we choose thin realizations of the children. In the resulting tree
we flag the unique leaf accepted from \(q\) and choose any
successful run. If the flag lies in child \(d\), we denote the
state there by \(q_d\) and the opposite state by \(q_{1-d}\).

On every thin realization of \(x_d\), state \(q_d\) has some
successful flag by the second set of the record. On every thin
realization of \(x_{1-d}\), state \(q_{1-d}\) succeeds without a
flag by the first set. Two different successful flags from \(q_d\)
on any one child tree could therefore be combined with a fixed
opposite tree and the chosen row, contradicting uniqueness from
\(q\). Thus \((x_d,q_d)\) is a vertex. Moreover, for every pair
of thin realizations of the child records the unique leaf for
\(q\) is precisely the unique leaf for \(q_d\) in child \(d\),
prefixed by \(d\). This justifies the edge labelled
\((d,x_{1-d})\) to \((x_d,q_d)\).

By Proposition~\ref{prop:spine} this nonempty graph has a walk
realizing a periodic spine. Attaching thin realizations at its
sides gives a thin tree. Applying the preceding implication at
successive positions places the unique leaf for the starting
vertex below every finite prefix of the spine. This contradicts
the finite depth of a leaf.
\end{proof}

\section{Sections and simultaneous substitution}\label{sec:substitution}

We return to Theorem~\ref{thm:decision}. The input automaton assigns a
profile to every subtree. In an equivalent unambiguous automaton,
two subtrees with the same input profile might be accepted from
different sets of states. We need to understand which substitutions
can be justified using the input profiles alone.

The given automaton \(\A\) over \(\Sigma\) need not be unambiguous.
We write \(h(t)=\Prof_{\A}(t)\) and put
\[
      S=\{h(t):t\in\Trees_\Sigma\},\qquad
      X(D)=\{t:h(t)\in D\}\quad(D\subseteq S).
\]
From now on \(S\) denotes this alphabet of \emph{exact symbols},
possibly including the empty profile. A subset of the state set
is realizable exactly when some tree admits a successful run from
each member and none from any other state. The tests of
Section~\ref{sec:prelim} therefore compute \(S\) and give a regular
representative of each symbol. We obtain each \(f_a:S^2\to S\)
from~\eqref{eq:parent}. For a symbol \(s\) we write \(X_s=X(\{s\})\).

\subsection{Admissible sets and their partitions}

We call a tree language unambiguous if it has a UPTA presentation.
A set \(D\subseteq S\) is \emph{admissible} if \(X(D)\) is
unambiguous. Admissibility will serve to identify a successful
candidate in the proof of completeness. The algorithm can
enumerate candidates without testing admissibility.

Unambiguous languages are closed under finite intersections and
finite disjoint unions. For intersection the automata run in
parallel with a deterministic parity word monitor for the
conjunction of their path conditions. Every successful product
run projects to successful runs in the factors, which in turn
determine the monitor everywhere. For a disjoint union we use
tagged copies of the alternatives and a fresh initial state with
all their initial rows, each pointing into its own copy.
The initial priority affects only a finite prefix. At most one
alternative accepts any given tree, and the empty union has a
presentation with no rows. Both closure properties carry over
to admissible subsets of \(S\).

For a nonempty admissible \(D\), we denote by \(\Part(D)\) its
finest partition into nonempty admissible sets. It exists because
there are only finitely many partitions of \(D\) and their common
refinement uses intersections. A nonempty admissible set is
\emph{indecomposable} if it admits no nontrivial partition into
admissible sets. Each block of \(\Part(D)\) is indecomposable.
Conversely, intersecting an indecomposable admissible subset of
\(D\) with the blocks shows that it lies in a single block.

To understand which subtrees can replace one another, we fix an
exterior tree with holes at an antichain indexed by \(I\), finite
or countably infinite. A filling replaces the entire cone at
each hole. For an admissible target \(H\), membership of the
filled tree in \(X(H)\) depends only on the vector of symbols,
by Lemma~\ref{lem:grafting}. We write \(F\subseteq S^I\) for
the set of accepted vectors. For \(x\in F\) and \(i\in I\), we
define the one-hole section by
\begin{equation}\label{eq:section}
 D_i(x)=\{s\in S:x[i\leftarrow s]\in F\},
\end{equation}
where only the indicated coordinate changes.

\begin{lemma}[One-hole sections]\label{lem:onehole}
Each \(D_i(x)\) is admissible. For a fixed trimmed UPTA for
\(X(H)\), the possible partitions of \(X(D_i(x))\) by entering
states, as the other fillings vary with their prescribed symbols,
form a finite family.
\end{lemma}
\begin{proof}
With the other fillings fixed, we consider each state \(q\)
that enters hole \(i\) in some successful completion by the
chosen UPTA. Its entire state language lies in the accepted
section, since any successful run from \(q\) can be grafted into
that completion. These languages cover the section. If two
distinct entering states accepted the same tree, grafting it
into their respective witnessing runs would give two accepting
runs from the initial state on the same input. Thus the state
languages are disjoint. Each is unambiguous by trimming, so
their union \(X(D_i(x))\) is unambiguous. As the other fillings
vary, each partition still uses a subset of the finitely many
state languages of the same UPTA.
\end{proof}

The partition by entering states need not induce a partition of
the symbols. A single fiber \(X_s\) may meet several of its parts.
We therefore ask which pairs of fibers must share a part in
every finite partition of the section into unambiguous languages.

\subsection{A graph on the symbols of a section}

For each nonempty admissible \(D\) we put an undirected edge
\(s\sim_D t\) between \(s,t\in D\) if \emph{every} finite
partition of \(X(D)\) into unambiguous languages has a part
meeting both \(X_s\) and \(X_t\). Each symbol is realizable, so
the relation is reflexive. We write \(N_D(s)=\{t:s\sim_D t\}\).

Besides identifying the indecomposable blocks, this graph lets
us follow an edge as the section changes. It suffices for the
new section to contain the entire old neighborhood of one
endpoint.

\begin{lemma}\label{lem:neighbors}
The connected components of \(\sim_D\) are precisely
\(\Part(D)\). For nonempty admissible \(D,E\) and \(s\in D\),
\begin{equation}\label{eq:neighbor}
            N_D(s)\subseteq E
             \quad\Longrightarrow\quad N_D(s)\subseteq N_E(s).
\end{equation}
\end{lemma}
\begin{proof}
Each nonedge has a witnessing finite partition into unambiguous
languages. Their common refinement \(\Pi_D\) is finite and has
unambiguous parts by closure under intersection. If there are
no nonedges we use the one-part partition. The symbols met by
any one part form a clique. Thus the inverse image of each
component is a disjoint union of parts and is unambiguous.
Conversely, an admissible partition of \(D\) gives a partition
of \(X(D)\) that cannot split an edge. This proves the assertion
about components.

If \(N_D(s)\subseteq E\), every part of \(\Pi_D\) meeting
\(X_s\) lies inside \(X(E)\) by the clique property. We refine
just these parts by \(\Pi_E\). In the resulting finite partition
of \(X(D)\) into unambiguous languages, every \(t\sim_D s\)
still shares a part with \(s\). That part lies in a part of
\(\Pi_E\), where the clique property gives \(t\sim_E s\).
\end{proof}

\subsection{Changing all holes at once}

For \(x\in F\) we write \(C_i(x)\) for the block of \(\Part(D_i(x))\)
containing \(x_i\). Changing one coordinate can alter the sections
at all the others. Moreover, for countably many holes even a
sequence of valid finite changes gives no reason for the limit
to be accepted. We address both difficulties by moving one edge
at every coordinate simultaneously, and showing that the blocks
survive each such step.

\begin{proposition}[Simultaneous substitution]\label{prop:substitute}
For every \(x\in F\),
\begin{equation}\label{eq:product}
                         \prod_{i\in I} C_i(x)\subseteq F .
\end{equation}
If \(y\) belongs to this product, then \(C_i(y)=C_i(x)\) for
every \(i\). In particular the distinct products partition \(F\).
\end{proposition}
\begin{proof}
We first prove acceptance for a vector obtained in one step,
meaning that \(y_i\in N_{D_i(x)}(x_i)\) for every \(i\).
We fix one trimmed UPTA for \(X(H)\). For each \(i\) we form the common
refinement of all the entering-state partitions of
Lemma~\ref{lem:onehole} as the other fillings range over
\emph{all} trees with symbols \(x_j\), \(j\ne i\).
This is a finite partition of \(X(D_i(x))\) into unambiguous
languages. By the edge hypothesis some part meets both
\(X_{x_i}\) and \(X_{y_i}\). We choose trees \(t_i,t'_i\) in
that part with the respective symbols. Since the refinement
accounts for every choice of the other fillings with their
prescribed symbols, we can choose all these pairs before fixing
any accepting run.

The completion with the \(t_i\) is accepted because \(x\in F\).
At every hole the entering state of its successful run also
accepts \(t'_i\), since the refinement included the partition for
the actual other fillings. We can therefore graft successful runs
on all the \(t'_i\) simultaneously. Each branch enters at most one
replaced cone, so the new completion is accepted and \(y\in F\).

We next show that this step preserves the blocks. For a fixed
\(i\) and an arbitrary \(s\in C_i(x)\), Lemma~\ref{lem:neighbors}
gives a path from \(x_i\) to \(s\) in the graph of \(D_i(x)\).
Along this path we keep every other coordinate at its \(x\)-value.
Each intermediate vector \(v\) satisfies \(v\in F\) and
\(D_i(v)=D_i(x)\). For a step from \(v\) to \(v'\) and any
coordinate \(j\ne i\), the first part of the proof allows that
step together with any change from \(x_j\) to a member of
\(N_{D_j(v)}(x_j)\). Consequently
\[
 N_{D_j(v)}(x_j)\subseteq D_j(v')
 \quad\Longrightarrow\quad
 N_{D_j(v)}(x_j)\subseteq N_{D_j(v')}(x_j)
\]
by~\eqref{eq:neighbor}. In particular the original edge from
\(x_j\) to \(y_j\) remains available all along the path. At its
end we can make these changes for all \(j\ne i\) at once while
keeping \(s\) at \(i\). This proves \(s\in D_i(y)\).

We have shown \(C_i(x)\subseteq D_i(y)\). The entire neighborhood
of each member of \(C_i(x)\) in \(D_i(x)\) lies in the component,
so~\eqref{eq:neighbor} preserves all its edges in \(D_i(y)\).
Since \(y_i\in C_i(x)\), this gives \(C_i(x)\subseteq C_i(y)\).
In particular the reverse edge from \(y_i\) to \(x_i\) is still
present. This holds for every \(i\), so the reverse simultaneous
step is now justified. The same argument in that direction gives
equality of all blocks.

Finally, an arbitrary point of the product can be reached in
a bounded number of simultaneous steps. In each component we
choose a simple path to the desired symbol and pad it with loops
to length \(|S|\). We follow the paths in parallel, one edge per
round. The preceding argument preserves both the components and
their edges, so every round is possible. This proves~\eqref{eq:product}
and invariance of the blocks. If two products intersect, they both
equal the product at any common vector. Each accepted vector
belongs to its own product.
\end{proof}

\section{A finite decision procedure}\label{sec:search}

The substitution proposition has two uses in the decision
procedure. At a binary node it gives a partition into rectangles.
Along a branch it allows all the side subtrees to vary independently
within their prescribed sets. We enumerate possible partitions
and check the resulting automata. Admissibility enters only in
the proof that this search succeeds on every nonempty positive instance.

The root symbols of accepted trees form the set
\[
                D_0=\{s\in S:q_{\mathrm{in}}\in s\},
        \qquad X(D_0)=\lang(\A).
\]
If \(D_0=\varnothing\), the algorithm returns a one-state
automaton without rows. Otherwise we use only the finite
data computed from \(\A\) and the operations of
Section~\ref{sec:prelim}.

\subsection{Candidates and the branch condition}

The search ranges over all families
\(\mathcal{D}\subseteq 2^S\setminus\{\varnothing\}\) containing
\(D_0\). For each \(D\in\mathcal{D}\) and letter \(a\), the
possible pairs of child symbols form the finite relation
\begin{equation}\label{eq:F}
              F(D,a)=\{(x,y)\in S^2:f_a(x,y)\in D\}.
\end{equation}
A candidate specifies, for each such relation, a partition into
nonempty rectangles \(D'\times D''\) with
\(D',D''\in\mathcal{D}\). The empty relation has the empty
partition. The algorithm enumerates every combination of these
choices. A family for which some required partition does not exist
contributes no candidate. The list is finite.

For a fixed candidate, a set labelling \(v\mapsto D_v\) of an
input \(t\) starts at \(D_\epsilon=D_0\). At each node the pair
of child labels must form a rectangle \(D_{v0}\times D_{v1}\)
of the partition for \((D_v,t(v))\). This condition propagates
correctness of the labels from the children to their parent.
On an infinite tree there need be no level at which to start
such an induction.

We therefore also test the prediction at the start of every
branch suffix, allowing all side symbols permitted by the
labelling. A branch \(v_0=\epsilon,v_{i+1}=v_i d_i\) yields the word
\begin{equation}\label{eq:word}
   (D_{v_i},a_i,d_i,E_i)_{i\geq 0},\qquad
   a_i=t(v_i),\qquad E_i=D_{v_i\cdot(1-d_i)} .
\end{equation}
For \(j\geq 0\), the tree \(T_j((s_i)_{i\geq j})\) has spine
letters \(a_i\), continuing directions \(d_i\) and arbitrary
side trees of exact symbols \(s_i\) for \(i\geq j\).
By grafting, its root symbol is independent of the realizations.
Our \emph{suffix condition} requires that on every branch and
for every starting index \(j\geq 0\),
\begin{equation}\label{eq:suffix}
  h\bigl(T_j((s_i)_{i\geq j})\bigr)\in D_{v_j}
      \quad\text{for every }(s_i)_{i\geq j}\in\prod_{i\geq j} E_i .
\end{equation}
We call a set labelling successful if it satisfies both the
rectangle and the suffix conditions. To preserve unambiguity
we need to check the latter without introducing any additional
choice of run once the set labelling is given.

\begin{lemma}\label{lem:monitor}
One can effectively construct a parity tree automaton whose
accepting runs are in bijection with the successful set labellings
of the candidate, separately on each input tree.
\end{lemma}
\begin{proof}
For a suffix annotated with a side symbol \(s_i\in E_i\) at
every position, we can test membership in the root profile one
state at a time. For each state \(q\) of \(\A\), a nondeterministic
word automaton starts in \(q\) and at position \(i\), from state
\(p\), chooses a row \((p,a_i,p_0,p_1)\) with \(p_{1-d_i}\in s_i\),
continuing in \(p_{d_i}\). Its priorities are those of \(\A\).
It accepts exactly when there is a successful run from \(q\) on
the corresponding tree. One direction follows by restricting a
run to the spine, the other by grafting successful side runs.

A Boolean combination of these tests expresses that the root
symbol is exactly \(s\), by requiring success for every \(q\in s\)
and failure for every \(q\notin s\). A word automaton for a
violation guesses the beginning of a suffix, remembers its
starting set and checks that the exact symbol lies outside that
set. A run that waits forever to start the suffix rejects. We
project away the side annotations only after requiring
\(s_i\in E_i\) and forming the Boolean combination. Thus the
positive and negative state tests use the \emph{same} side
sequence. Complementation and determinization give a deterministic
parity word monitor for~\eqref{eq:suffix}.

The tree automaton pairs each set label with the monitor state
before the current position is read. At the root the monitor is
in its initial state. Given a rectangle, the monitor state sent
to child \(d\) is its update on the current set, input letter,
\(d\) and opposite-child set. The priority is that of the monitor.
Each set labelling determines exactly one monitor labelling by
recursion, proving the bijection.
\end{proof}

\subsection{Certification and soundness}

A candidate passes certification if it satisfies both of the
following conditions.
\begin{enumerate}
\item\label{test:correct}
For every tree and every successful set labelling, we have
\(h(t_v)\in D_v\) at every node \(v\).
\item\label{test:complete}
Every tree in \(\lang(\A)\) has a successful set labelling.
\end{enumerate}
A counterexample to the first condition is expressible in MSO.
It consists of an input tree, an accepting candidate run and a
node at which the predicted set omits the exact symbol. The
second condition is regular language inclusion. Both tests are
effective by Section~\ref{sec:prelim} and Lemma~\ref{lem:monitor}.

For a candidate passing both tests the algorithm returns the
automaton of Lemma~\ref{lem:monitor}. Test~\ref{test:correct}
gives soundness at the root and also implies uniqueness.
Indeed, if two successful labellings agree at a node, their
rectangles there both contain the true pair
\((h(t_{v0}),h(t_{v1}))\) by correctness at the children.
Exactly one rectangle in the partition contains that pair.
Induction from the common root gives agreement everywhere.
Since the monitor is deterministic, the returned automaton is
unambiguous. Test~\ref{test:complete} gives equality of languages.

If no candidate passes both tests, the algorithm answers negatively.
To justify this answer we must show that some candidate passes
both tests whenever the language is unambiguous.

\subsection{A candidate on every positive instance}

We now assume that \(X(D_0)\) is nonempty and unambiguous.
We take \(\mathcal{D}\) to be the family of all nonempty
admissible subsets of \(S\). For each \(D,a\) we use the exterior
consisting of a root labelled \(a\) with holes at its two children.
For target \(X(D)\) the accepted vectors are precisely \(F(D,a)\).
By Proposition~\ref{prop:substitute} the distinct products of
the two section blocks partition this relation into rectangles.
Their factors are indecomposable admissible sets and hence belong
to \(\mathcal{D}\). This candidate occurs in the enumeration.

On an accepted tree the actual child symbols determine the
rectangle at each node. The point to check is that this choice
also works for every simultaneous change of the side subtrees
allowed along a branch.

\begin{lemma}\label{lem:truelabel}
The chosen candidate passes Test~\ref{test:complete}.
\end{lemma}
\begin{proof}
For \(t\in X(D_0)\) we choose recursively at each node the rectangle
containing the true child symbols. Whenever \(h(t_v)\in D_v\),
the true child pair belongs to \(F(D_v,t(v))\), so the recursion
is defined and preserves membership at both children.

For an arbitrary branch suffix starting at \(v_j\), we use target
\(X(D_{v_j})\) and take the suffix as exterior with a hole at each
opposite child. The actual sibling vector \(x\) is accepted.
For every \(i\geq j\), the entire opposite-child set \(E_i\) in
\eqref{eq:word} lies in the one-hole section \(D_i(x)\) of this
exterior. Indeed, changing just that sibling within \(E_i\) keeps
the two child symbols in the chosen rectangle at \(v_i\).
Membership in the prescribed parent set then propagates up the
finite segment to \(v_j\).

Now \(E_i\) is indecomposable and admissible, and contains \(x_i\).
It therefore lies in \(C_i(x)\), the section block containing
\(x_i\). Proposition~\ref{prop:substitute} permits arbitrary
changes in all the \(E_i\) simultaneously. This is precisely
\eqref{eq:suffix} for the chosen suffix. All suffixes on all
branches satisfy it, so the labelling is successful.
\end{proof}

\subsection{An incorrect labelling would give a separator}

We still have to prove that every successful labelling for this
candidate is correct at every node. Starting at an incorrect node,
we use marks to indicate where a subtree is to be replaced by a
tree in its prescribed language. If the root prediction remains
wrong after the replacements, the error must persist in at least
one child at every step. The suffix condition rules out a tail
along which exactly one child inherits the error. The following
branching observation, used again in Section~\ref{sec:square},
then gives uncountably many branches avoiding all marks.

\begin{lemma}\label{lem:splits}
Let a nonempty prefix-closed binary tree have at least one child
at every node. If there is no infinite path starting at any node
and thereafter always taking a sole child, the tree has
uncountably many infinite branches.
\end{lemma}
\begin{proof}
From any node, following sole children eventually leads to a
split. Each infinite bit sequence determines a branch by specifying
the child at each successive split. Two different sequences give
branches that diverge at their first different choice.
\end{proof}

\begin{lemma}\label{lem:correct}
The chosen candidate passes Test~\ref{test:correct}.
\end{lemma}
\begin{proof}
If the test fails, the regular witness property applied to the
MSO test on the annotated alphabet gives a regular tree together
with a successful set labelling that is incorrect at some node.
The cone rooted at the incorrect node is still regular. Its
rectangles remain valid, and it inherits the branch condition
because that condition tests every suffix.

We write \(g\) for this restricted annotated tree, with letter
\(a_v\) and set \(D_v\) at \(v\), and \(g^\circ\) for its letter
projection. With \(D_*=D_\epsilon\) in the restricted tree, we
have \(g^\circ\notin X(D_*)\). Nevertheless, at each node \(v\)
the prescribed languages satisfy two conditions.
\begin{enumerate}
\item\label{item:binary}
A root labelled \(a_v\) with arbitrary children in \(X(D_{v0})\)
and \(X(D_{v1})\) gives a tree in \(X(D_v)\).
\item\label{item:infinite}
Retaining the letters and directions of any infinite branch from
\(v\) and attaching arbitrary trees in the prescribed opposite-child
languages gives a tree in \(X(D_v)\).
\end{enumerate}
The first follows from the rectangle property and the second
from~\eqref{eq:suffix}. Both hold even at nodes where the
prediction is wrong.

We use the annotations to define a substitution on bit-labelled
trees. We choose a regular \(r_D\in X(D)\) for each
\(D\in\mathcal{D}\) by realizing one of its symbols. The map
\(G:\Trees_{\Dir}\to\Trees_\Sigma\) starts at the root and acts
at each visited address \(v\) as follows. On zero it outputs
\(a_v\) and visits both children. On one it substitutes \(r_{D_v}\)
for the entire cone and visits no descendant of \(v\). The finite
generator of \(g\) supplies the annotation at every visited node.
The proposed separator is
\[
                         R=G^{-1}(X(D_*)).
\]
We have \(G(Z)=g^\circ\), so \(Z\notin R\).

To prove unambiguity of this inverse image, we use admissibility
of \(D_*\) to choose a UPTA \(\B\) for \(X(D_*)\).
The automaton on bits stores a state \(q\) of \(\B\) together
with the current generator vertex of \(g\). On zero it simulates
a row of \(\B\) on \(a_v\), passing the two forced successor
vertices to the children with their respective states. On one
there is exactly one row, leading to two copies of a fresh
universal sink, if \(q\in\Prof_{\B}(r_{D_v})\), and no row
otherwise. These are finite membership tests. Each visited node
has the priority of its \(\B\)-state. The sink has even priority
and its unique row on either letter returns two copies of itself.

An accepting run on the output restricts to an accepting run on
the input by using the sink below each stopping point. Conversely,
an accepting input run expands to an output run by grafting at
each stopping point a successful run on the fixed substitute
from the entering state. Each branch either enters a substitute
or stays forever at visited nodes, so the expansion accepts.
Two different successful input runs would have to differ in
their \(\B\)-states at some visited node, since visits, generator
vertices and sink runs are forced. Expansion preserves that
difference on the same output tree, contradicting unambiguity
of \(\B\). Thus \(R\) has a UPTA.

It remains to show that every rejected tree has uncountably
many all-zero branches. For \(t\notin R\), a visited node \(v\)
is \emph{bad} if
\(G(t)_v\notin X(D_v)\). We consider the tree of bad nodes
connected to the root, namely
\[
 B=\{v:\text{every prefix of }v\text{, including }v\text{, is visited and bad}\}.
\]
This prefix-closed tree contains the root. Every \(v\in B\)
carries input zero, since a mark would have caused substitution
of a tree in the prescribed language. Thus both children are
visited. At least one is bad by condition~\ref{item:binary} and
hence belongs to \(B\). If just one belongs to \(B\), the other
is good, since all its proper prefixes are in \(B\).

Along an infinite path of sole children in \(B\), the output
would retain the letters of \(g\) and every opposite output cone
would lie in its prescribed language. Condition~\ref{item:infinite}
would make the starting node of this path good, contradicting
its membership in \(B\). Lemma~\ref{lem:splits} now gives
uncountably many branches of \(B\), all zero in \(t\).

We have proved \(\Thin\subseteq R\) and \(Z\notin R\). This
contradicts Theorem~\ref{thm:erasure}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:decision}]
The enumeration is finite, and the monitor construction and both
tests terminate for each candidate. Certification ensures that
any returned automaton is correct and unambiguous. On a positive
instance with nonempty language, Lemmas~\ref{lem:truelabel}
and~\ref{lem:correct} give a candidate passing both tests.
The empty language is handled separately. Hence exhausting
the enumeration without finding such a candidate justifies a
negative answer.
\end{proof}

\section{Minimal closed algebras of square size}\label{sec:square}

In the proof of nonseparation, extending a walk by one edge and
returning to a fixed vertex play different roles. One might hope
to get a contradiction just by examining the possible extensions.
We give a family of examples in which three necessary tests based
on extensions and powers all succeed, but the coverage condition
obtained from returns fails. The tests refer only to the binary
operation, so they are independent of the choice of a fixed point
for each periodic product.

\subsection{Three tests on the binary operation}

We assume that \(f:P^2\to P\) is onto and that its context monoid
\(M\) satisfies~\eqref{eq:fix}. With \(m=|P|\), we impose the
following three tests successively.
\begin{enumerate}
\item\label{item:powers}
\emph{Powers.} For each \(d\in\Dir\), some \(h\in M\) and
\(s\in P\) satisfy \(\rank((h u_{d,s})^m)>1\).
\item\label{item:active}
\emph{Extensions.} Initially all nonconstant maps in \(M\) belong
to \(A_p\) for every \(p\in P\). A map \(g\in A_p\) is
deleted if some decomposition \(p=f(x,y)\) fails both alternatives
\begin{equation}\label{eq:active}
             g u_{0,y}\in A_x \qquad\text{or}\qquad
             g u_{1,x}\in A_y .
\end{equation}
The test passes if at stabilization \(\id\in A_p\) for every \(p\).
\item\label{item:exit}
\emph{Exits.} For each \((d,s)\) there must be some \(p\in P\)
with \(u_{d,s}(p)=p\) and \(u_{1-d,p}\in A_s\).
\end{enumerate}
Among families of nonconstant maps, deletion computes the
greatest family satisfying the extension condition. No such
family can lose a first member during deletion, and the surviving
family satisfies the condition at stabilization.

The reason for these tests lies in the properties of the
hypothetical component \(K\) in the proof of
Proposition~\ref{prop:spine}, just before the application of
Lemma~\ref{lem:constant}. It covers \(P\), has no nonempty walk
with constant product and realizes no periodic spine. In particular
\(m>1\). The product of every walk ending over \(p\), including
the empty walk, survives in \(A_p\), since each decomposition
allows an extension by an edge in \(K\).

For a constant letter \((d,s)\), a walk starting over
\(p=\lambda((d,s))\) can use the decomposition given by
\(u_{d,s}(p)=p\). There must eventually be an edge allowing exit in
direction \(1-d\), since otherwise the walk would realize the
constant spine. This edge has product \(u_{1-d,p}\) and ends over
\(s\). This proves the exit requirement and supplies edges in both
directions. For an edge in either direction, a return walk of
product \(h\) closes the edge into a cycle. Starting the cycle
just after the edge gives a product \(h u_{d,s}\), where the
subscripts now denote the direction and side value of that edge.
All positive powers of this product are nonconstant.
For a map on \(m\) points the sizes of the successive images
stabilize by exponent \(m\), which explains the finite power test.

None of the three tests requires the simultaneous return
in~\eqref{eq:inverse}. The next example passes all three even
when the spine values come from an evaluation of trees.

\subsection{The digit-pair construction}

\begin{proposition}\label{prop:square}
For every \(k\geq 2\) there is a minimal nonempty closed algebra
on \(k^2\) values whose binary operation is onto and satisfies
\eqref{eq:fix} for its context monoid, as well as the powers,
extensions and exits tests. The algebra has actual periodic spine
values on trees in \(\Thin\), yet fails the coverage condition of
Remark~\ref{rem:coverage}.
\end{proposition}
\begin{proof}
We use the digits \(K=\{0,\ldots,k-1\}\) with their usual order
and addition modulo \(k\). The operation on \(P=K^2\) is
\begin{equation}\label{eq:square}
                  f((a,b),(c,d))=(b,c).
\end{equation}
The parent takes one digit from each child, so the operation is
onto. For \(k=2\), numbering the pairs in lexicographic order
from zero gives the table
\[
 \begin{array}{c|cccc}
 f&0&1&2&3\\ \hline
 0&0&0&1&1\\
 1&2&2&3&3\\
 2&0&0&1&1\\
 3&2&2&3&3
 \end{array}
\]

To evaluate a tree, we give a mark the value \((0,0)\) and
ignore its descendants. The coordinates are numbered
\(0,1\). At a zero node \(v\), coordinate \(d\) copies coordinate
\(1-d\) of child \(vd\), as in~\eqref{eq:square}. Following a
single coordinate down the tree therefore gives alternating
directions. A mark settles the value if the path reaches one.
For an infinite path \(v_0,v_1,\ldots\) of this kind through zero
nodes, we write \(d_i\) for the direction taken at \(v_i\) and
\(z_i\) for the digit in coordinate \(1-d_i\) at \(v_i\).
The digit sought at \(v_0\) is defined to be
\begin{equation}\label{eq:digit}
    1+\min\{c\in K:z_i=c\text{ for infinitely many }i\}
                         \pmod{k}.
\end{equation}
This rule applies at every start of an infinite copy path.
Deleting a finite prefix leaves the right-hand side unchanged,
as required by the copying equations.

We verify existence and uniqueness of the evaluation on every
tree in \(\Thin\). Two uniquely evaluated children determine
their zero parent by copying, including the infinite rule since
it shifts to the corresponding child. On any zero spine with
uniquely evaluated sides, a copy request either reaches a side
after finitely many steps or follows the spine forever. In the
first case the side determines the digit, and any infinite rule
continuing inside the side is preserved by finite prefixing. In
the second case the directions alternate and every \(z_i\) in
\eqref{eq:digit} is read directly from coordinate \(d_i\) of
the side at \(v_i\). This uniquely determines all requested
digits, with consistency between successive positions given by
prefix invariance. Thus a spine with uniquely evaluated sides
has a unique evaluation, depending at its root only on the
directions and side values.

If a tree in \(\Thin\) failed to have exactly one evaluation,
its root would be zero and at least one child would fail in the
same way. In the prefix-closed tree of failures connected to
the root, the spine calculation excludes an infinite path of
sole failing children. Lemma~\ref{lem:splits} would therefore
give uncountably many all-zero branches, a contradiction.
The calculation also specifies the spine operations for arbitrary
prescribed side pairs, before choosing any representatives.

To prove minimality it suffices to generate every pair from an
arbitrary one. The reversal of \(p=(a,b)\) is \(f(p,p)=(b,a)\).
Combining \(p\) with its reversal gives \((b,b)\).
With constant sides \((b,b)\) and periodic directions \(0,1\),
the spine has value \((b+1,b)\) by~\eqref{eq:digit}. Reversal
followed by a binary combination now gives \((b+1,b+1)\).
Thus every nonempty closed set contains all diagonals, and two
diagonals give any ordered pair. In particular all pairs arise
from the marked tree with value \((0,0)\) by binary combinations
and periodic spines, so all have regular realizations in \(\Thin\).

The three tests reduce to the behavior of a single digit.
For \(s=(s_0,s_1)\), the maps on \(x=(x_0,x_1)\) are
\[
         u_{0,s}(x)=(x_1,s_0),\qquad
         u_{1,s}(x)=(s_1,x_0).
\]
Every nonempty product is constant or copies one input digit to
one output position and fixes the other output digit. Each product
has a fixed point. If the copied digit stays in its position,
only the other digit is prescribed. If it changes position, both
digits can equal the fixed output digit. Products of two opposite
directions in either order are nonconstant idempotents, proving
the powers test. For extensions, every nonconstant map survives
at every value. A map reading digit \(d\) can continue into child
\(d\), which keeps that digit variable. Either child works for
the identity. For exits, any fixed point of the constant-letter
map suffices, since the opposite map is always nonconstant and
therefore survives.

The same restriction to one digit prevents coverage. An idempotent
image with at least two elements is the whole square, a row or a
column. For any \(a\) in such an image there is a \(z\) in it
differing in just one digit, at position \(d\). Any transformation
\(t\) keeping \(t(a)\) and \(t(z)\) distinct must retain the
differing digit in some position, including when \(t=\id\).
Hence \(t(a)\) cannot be a diagonal \((c,c)\) with \(c\ne a_d\).
The entries of a reversible pair are distinct, so no such pair
has this diagonal as its first coordinate. This excludes every
choice of image and base point.
\end{proof}

\section{Finite checks and reproducibility}\label{sec:checks}

The program \texttt{verify.py} checks finite instances of the
algebraic arguments and constructs regular erasure witnesses.
It uses only the Python standard library. The proofs for arbitrary
sizes are independent of the enumerations.

\subsection{Tables and transformation monoids}

For each size \(m\leq 4\), the program enumerates onto binary
tables whose rows and columns generate a monoid satisfying
\eqref{eq:fix}. Table~\ref{tab:counts} counts \emph{labelled}
tables. The first column of counts includes surjectivity and
the fixed-point test. The next three add the successive tests of
Section~\ref{sec:square}. The last requires an idempotent image
of size at least two with some base point satisfying coverage.
Although the counts are cumulative, the program checks coverage
even for tables failing an intermediate test.

\begin{table}[htbp]
\centering
\caption{Cumulative counts of binary operations on \(m\) points.}
\label{tab:counts}
\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
\(m\)&Fixed points&Powers&Extensions&Exits&Coverage\\
\midrule
1 & 1 & 0 & 0 & 0 & 0\\
2 & 4 & 2 & 0 & 0 & 0\\
3 & 659 & 579 & 72 & 0 & 0\\
4 & \(2\,180\,302\) & \(2\,155\,744\) & \(186\,724\) & \(20\,784\) & 0\\
\bottomrule
\end{tabular}
\end{table}

The enumeration chooses a row and a column at each successive
index, matching entries at intersections. A pair of generators
producing a fixed-point-free transformation already precludes
completion. The program precomputes this pairwise compatibility
and checks the entire generated monoid on completed representatives.

Simultaneous renaming of arguments and values, as well as
transposition, preserves the tests. The search keeps the
lexicographically least row list in each orbit. It discards a
partial table if a chosen row, or a column after transposition,
can be moved to the first position with a smaller first row.
At completion the program checks all ties for the first row and
weights the orbit by \(2m!/|\operatorname{Stab}(f)|\).
For \(m\leq 3\) a direct enumeration without symmetry reduction
checks the first count. On four points there are \(46\,340\)
orbits after the first test and \(449\) after exits.

Independently, the program enumerates the \(449\) monoids on
three labelled points satisfying~\eqref{eq:fix}. Within each
monoid it counts each distinct idempotent image of size at least
two once for each choice of base point in that image. For all
\(2\,679\) pointed images it checks the directed comparison and
reversible-pair obstruction using transitive closure and ordered-pair
orbits. It also tests the group on three disjoint pairs generated
by flipping any two pairs at once. Each element has a fixed point,
although none is common to the whole group. The digit-pair construction
is checked at \(k=2,3,4,5\), including generation from each
singleton by binary combinations and alternating spines.

\subsection{Regular witnesses}

For Proposition~\ref{prop:budget} with \(k=0,1,2,3\), the program
checks that the pair consisting of the discovery round and the
branch rank is exactly \((k+1,k+1)\). Membership games on the
resulting finite generators independently check their profiles.
For comparison, the ambiguous automaton that guesses an arbitrary
path to a mark accepts every tree in \(\Thin\) from its search
state and rejects \(Z\). For this table the saturation finds no
profile satisfying the inclusion.

The program compares period products with full membership games
in \(75\) random trials with seed \(711\), taking \(25\) trials
at each of \(2,3,4\) states. For each state and bit it samples
between zero and three distinct rows. State priorities are drawn
independently from \(0\) through \(4\), so a trial may use just
one parity. Period lengths range from \(1\) to \(6\). At each
position the program samples a direction from \(\Dir\) and a side
tree from \(\{Z,O\}\). It compares the entire root profile, including
cases where the product relation is empty. A separate fixed example
tests a nonempty product with competing even and odd loops and
higher priorities confined to the first step.

The rank computation uses the strongly connected components of
the zero vertices reachable from the root along zeros. A vertex
with two child edges inside its component permits independent
binary choices on repeated returns, even when the two successors
coincide. The resulting branch set contains a perfect subset.

In the absence of such a vertex each cyclic component is a simple
directed cycle. If \(j\) is the largest rank among its exit cones,
with zero for empty cones, the branch staying on the cycle
survives \(j\) derivatives. Indeed, exits of maximal rank recur
arbitrarily far down that branch. For each \(i<j\) those exits
contain points of the \(i\)-th derivative arbitrarily close to
it. After \(j\) derivatives only the branch itself remains, so
the component has rank \(j+1\). An acyclic zero vertex takes the
maximum of its children's ranks, and a marked root gives rank zero.
Processing the components in reverse topological order propagates
infinite rank from every reachable component containing a perfect
subset.

The game solver uses an explicit stack. Two further tests exercise
deep inputs. On \(1\,100\) states with priority equal to the state
number, zero keeps the state and one advances it cyclically in
both children. Exactly the even states accept \(Z\), while no state
accepts \(O\), giving a witness at round zero. In the rank test
both directions advance along a chain to the first mark at depth
\(349\), so the zero-branch set is empty and its rank is zero.

The implementation covers witness construction and the finite
checks above. The general decision procedure of
Section~\ref{sec:search}, including MSO decision and infinite-word
determinization, is given in the paper.

\section*{Formalization}
The accompanying Lean~4 archive \texttt{UPTA-Recognizability-lean4.tar.gz}
formalizes all numbered theorems, propositions, lemmas and corollaries
in this paper, including the decision procedure and witness construction
for statewise unambiguous automata, the nonconstructive erasure existence
theorem for general unambiguous parity tree automata, and the impossibility
of monadic second-order leaf choice on thin binary trees. The archive's
\texttt{SCOPE.md} records the Lean entry points, hypotheses and library
layout for each statement, while finite examples and randomized checks
remain in \texttt{verify.py}.

\section*{AI Disclosure}
Qian Peng and Peiwei Wu conceived the research program, shaped the theoretical framework and proof strategy, reviewed and revised the manuscript and the Lean 4 formalization scope, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, Lean 4 formalization, verification scripting, and manuscript drafting.

\end{document}